\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=28mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Local transport on a fixed family of graphs and simultaneous optimality for three word costs},pdfauthor={Li Haoye}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\PSp}{PSp}

\newcommand{\alp}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}

\newcommand{\word}[1]{\texttt{#1}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\title[Local transport and three word costs]{Local transport on a fixed family of graphs and simultaneous optimality for three word costs}
\author{Li Haoye}
\date{}
\begin{abstract}
For every integer \(t\ge0\) we construct a specific pair \(X,Y\)
generating \(\mathrm{Sp}_{670+84t}(9)\), of orders two and three with
product of order seven, and a transvection \(W\) in this group.
For each entry \(w^{-1}Ww\) we count the letters of \(w\) in
\(\{X,Y,Y^{-1}\}\), charging shared prefixes separately.
Among lists
generating the symplectic group, the minimum number of entries is
\(670+84t\), the least possible maximum length is \(28t+104\), and the
least sum of lengths is \(1176t^2+11796t+35927\). A single list attains
all three minima, also for the central quotient. Two expanding distance
balls determine the rank filtration up to a transient defect of one.
We prescribe three directions at the first levels at which they occur
and connect a basis by substitutions preserving word length.
\end{abstract}
\maketitle
\section*{Introduction}
How short can the conjugating words be if conjugates of a single
transvection are to generate a symplectic group? The directions have to
span. This gives lower bounds on the entire distribution of lengths.
Two difficulties remain. At the first level where spanning is possible,
the directions chosen for a basis may fall into mutually orthogonal
parts. Even a connected basis with one transvection in each direction
need not supply all parameters in the field.

We solve this problem for a particular pair of matrices in each of an
infinite sequence of dimensions. The underlying permutations use the
blocks of Lucchini and Tamburini \cite[p.~535]{LT} and Vsemirnov
\cite[Appendix A]{V}. We specify every edge and every exceptional row.
The optimization concerns conjugates of a \emph{fixed} element by words
over a \emph{fixed} alphabet. It is sensitive even to how a prefix shared
by two words is priced.

The rank calculation in Sections~\ref{rank} and~\ref{cost} leads to a
basis selection problem. In Section~\ref{transport} we reserve three
places in the basis for literal words. These suffice to obtain one
full root group. We can then alter other words without changing any of
the lengths. This gives generation in Sections~\ref{basis} and~\ref{full}.
Only in Section~\ref{seed} do we prove that the starting transvection
itself belongs to the triangle group image.

\section{The model and the three minima}\label{model}
Let \(K=\mathbb F_3[\mu]\) with \(\mu^2=1-\mu\). For an integer
\(t\ge0\) put \(k=335+42t\) and \(n=2k\). Use a hyperbolic basis
\(e_i,f_i\) for \(1\le i\le k\) with alternating form
\((e_i,f_j)=\delta_{ij}\) and both halves totally isotropic.
Matrices act on rows on the right. Write
\[
 z\tau_a(c)=z+c(z,a)a,\qquad g^w=w^{-1}gw,\qquad
 [g,h]=g^{-1}h^{-1}gh.
\]

\subsection*{The graph}
In each row of the following table the letter names the block and the
integer gives its size. Hyphens specify transpositions, with all other
positions fixed. In each block the other permutation consists of
successive forward cycles \((1\,2\,3),(4\,5\,6),\ldots\), fixing any
remaining positions.
{\small
\begin{verbatim}
Z 42 1-4 5-7 6-10 8-12 9-24 11-29 13-16 17-19 18-25 20-27 21-23 22-39 26-30
    28-41 31-34 35-37 36-40 38-42
E 28 1-28 2-7 3-4 5-12 6-19 8-23 9-14 11-15 16-20 17-22 18-25 21-24
M 108 3-4 5-14 6-7 8-10 9-15 11-24 12-31 13-17 16-21 18-25 19-64 20-22
    23-47 26-28 27-53 29-33 30-76 32-34 35-37 36-49 38-43 39-40 41-42 44-46
    45-50 48-98 51-89 52-56 54-68 55-61 57-58 59-60 62-67 63-65 66-94 69-70
    71-73 72-91 74-78 75-84 77-79 80-88 81-86 83-87 90-92 93-100 95-102
    96-103 97-101 99-105 104-106 107-108
O 7 2-4 3-7
\end{verbatim}
}
The original blocks \(Z,Z,E,M,M,O\) have permanent offsets
\(0,42,84,112,220,328\). Insert \(t\) copies of \(Z\) between the
two original ones, giving copy \(i\) offset \(335+42(i-1)\).
Write \(I_0,\ldots,I_{t+1}\) for the \(Z\)'s in left-to-right order.
Double subscripts specify a block and local position. A single
subscript is global. Between consecutive \(Z\)'s interchange positions
32 and 33 of the first with 2 and 3 of the second, respectively.
Make the following further joins, in each case matching entries in order.
\[
\begin{aligned}
(74,75)&\leftrightarrow(110,111),& (94,97)&\leftrightarrow(194,197),\\
(113,114)&\leftrightarrow(221,222),& (302,305)&\leftrightarrow(329,333).
\end{aligned}
\]
Call the resulting involution \(\xi\), and the permutation of order three
\(y_0\). Their undirected edges, with loops omitted, form our graph.
Write \(h\) for the simultaneous permutation action on the two halves.

\subsection*{Letters and costs}
For the triples \((a,b,c)=(2,14,56),(3,15,57)\) set
\[
 A=e_a+f_c,\quad B=f_a+\mu e_b,\qquad zP=z-2(z,B)A+2(z,A)B .
\]
Since \((A,B)=1\), this negates the plane and fixes its orthogonal
complement pointwise. The two planes are perpendicular and fixed
pointwise by \(h(\xi)\). With the respective maps \(P_0,P_1\), put
\[
 X=P_0P_1h(\xi),\qquad Y=h(y_0),\qquad
 \alp=\{\word{x},\word{y},\word{Y}\}.
\]
These letters evaluate to \(X,Y,Y^{-1}\), respectively. Reverse the
string and interchange \word{y} and \word{Y} to invert a word.
The exceptional rows, including the fixed rows in each triple, are
\begin{equation}\label{ex}
\begin{aligned}
 f_aX&=-f_a-2\mu e_b,& f_bX&=f_b+2\mu e_a+2\mu f_c,& f_cX&=f_c,\\
 e_aX&=-e_a-2f_c,&e_bX&=e_b,&e_cX&=e_c+2f_a+2\mu e_b .
\end{aligned}
\end{equation}
Set
\[
 F=f_{56},\quad u=F-FY=f_{56}-f_{57},\qquad W=\tau_u(\mu).
\]
In particular \(uX=u\) and \(u+uY+uY^{-1}=0\).
For a finite list \(\mathcal L=(w_1,\ldots,w_N)\) of words put
\(R=\max_i|w_i|\) and \(L=\sum_i|w_i|\). Each letter costs one, the
empty word zero. We start with \(W\) given, count each conjugator once
in the forward direction, and charge a common prefix separately for
each occurrence. Repetitions are allowed. Subsequent group operations
with the list entries cost nothing.

\begin{theorem}\label{main}
For every \(t\ge0\), among lists for which the \(W^{w_i}\) generate
\(\Sp_n(9)\), the three individual minima are
\[
 \boxed{\begin{aligned}
 N_{\min}&=670+84t,\\
 R_{\min}&=28t+104,\\
 L_{\min}&=1176t^2+11796t+35927 .
 \end{aligned}}
\]
One list attains all three. The same statement holds if only generation
of \(\PSp_n(9)\) by the images is required.
\end{theorem}
When minimizing either length cost we put no restriction on the list
size. Since \(W^w=\tau_{uw}(\mu)\), it suffices to follow a single
row, but only actual words supply entries. A linear combination of
short-word rows is not charged as a short word. The theorem does not
optimize shared straight-line programs, cancellation between entries,
the cost of producing the seed, or arbitrary generating sets.

\section{Rank at a given length}\label{rank}
Let
\[
 A_0=\{2,3\},\quad B_0=\{14,15\},\quad C=\{56,57\},\quad
 J=A_0\cup B_0,\qquad D=14t+27 .
\]
Write \(d(S,i)\) for graph distance from a set. Use the filtration and
balls
\[
\begin{aligned}
 U_m&=\Span_K\{uw:|w|\le m\},\\
 F_m&=\{i:d(C,i)\le m\},&
 E_m&=\{i:d(J,i)\le m-D-1\}.
\end{aligned}
\]
Negative-radius balls are empty.
\begin{lemma}\label{dim}
For \(m\ge0\),
\(d_m:=\dim U_m=|F_m|+|E_m|-\ind_{m<D+8}\).
\end{lemma}
\begin{proof}
The three ports in a single \(Z\) are \((2,3),(14,15),(32,33)\).
Starting simultaneously at the two vertices of any one port, successive
ball sizes for radii 0 through 13 are
\[
 2,\ 3,\ 4,\ 6,\ 8,\ 12,\ 14,\ 18,\ 22,\ 30,\ 34,\ 36,\ 38,\ 42 .
\]
Take unions with the three neighbours in Section~\ref{model} to
reproduce the row. The last four vertices are the other two ports.
Starting at either individual vertex still gives distance 13 to each
of these four vertices. Any excursion returns through the same port,
whose vertices are already adjacent. Thus \(d(A_0,B_0)=13\). From
\(C\) to each member of \(J\) one traverses \(t+2\) blocks and crosses
\(t+1\) joins, for a distance \(D\).

By \eqref{ex}, support is confined to \(f\)-rows in \(F_m\) and
\(e\)-rows in \(E_m\). The first change from \(f\) to \(e\) must
start in \(J\). A jump back from \(e_c\) occurs so late that the target
is already allowed. Through level \(D+7\), the two \(e\)-balls about
\(A_0,B_0\) are disjoint. Give weight 1 to the \(f\)-rows and
\(-1,-\mu^{-1}\) to the respective \(e\)-balls. The weighted sum
starts at zero. For a transition ending at \(m\le D+7\), an ordinary
\(e\)-edge starts at distance at most five from its own port, hence
stays within its six-ball. Edges between the two six-balls do exist,
for example \(24\)--\(23\) and \(29\)--\(30\), but they cannot be
crossed before level \(D+8\). Ordinary \(f\)-edges preserve the weight.
In \eqref{ex} the weighted sum for \(f_aX\) is \(-1+2=1\),
the increments in \(f_bX\) cancel, and \(e_aX\) has sum \(1-2=-1\).
The row \(e_c\) has not been reached. This proves the extra constraint.

For the opposite bound set \(\delta(w)=Fw-F\).
The values on \word{x}, \word{y}, \word{Y} are \(0,-u,uY^{-1}\).
Since \(\delta(wg)=\delta(w)g+\delta(g)\), we have
\(\delta(w)\in U_{|w|}\). A shortest path uses no involution loop
and so avoids any exceptional action of \word{x}. A shortest path
from 56 or 57 to \(i\) supplies \(f_i-F\) as \(\delta(w)\) or
\(\delta(w)-uw\), respectively. This uses no assumption that \(F\)
is already available.

Write \(L_j=f_j-F\). At level \(D+1\) we obtain
\[
 \frac{L_bX-L_b}{2\mu}=e_a+f_c,\qquad
 -\frac{L_a+L_aX}{2\mu}=e_b+\mu^{-1}F.
\]
Subtract \(f_c-F\) from the first vector. Propagate along ordinary
shortest paths using
\((e_j+\alpha F)w-\alpha\delta(w)=e_jw+\alpha F\).
Taking pivots outside the column of \(F\) gives all but one dimension.
At level \(D+8\), reach 24 at distances 6 and 7 from opposite ends
of the path
\[
 2,\ 1,\ 4,\ 5,\ 7,\ 9,\ 24,\ 23,\ 21,\ 19,\ 17,\ 16,\ 13,\ 14 .
\]
The difference of the two rows yields \((1-\mu^{-1})F\ne0\).
From this point on all reachable columns separate.
\end{proof}

\begin{corollary}
If \(a+b+|w|<2D+1\) then \((U_a,U_bw)=0\).
In particular a word taking \(u\) to a nonorthogonal neighbour has
length at least \(2D+1\).
\end{corollary}
Indeed neither \(e_{56}\) nor \(e_{57}\) can occur earlier, and
\((ug,uhw)=(u,uhwg^{-1})\). Section~\ref{transport} attains this
bound for the first neighbour of \(u\).

\section{Distance sums and the last column}\label{cost}
If the directions fail to span, the transvections fix a line in their
common perpendicular space. The full group, even projectively, moves
that line. From any successful list select \(n\) independent directions.
We do not need the selected sublist to generate. At most \(d_m\) of
their lengths \(\ell_i\) can be at most \(m\). Thus \(N\ge n\),
the maximum length is at least the first full-rank level, and
\[
 L\ge\sum_i\ell_i=\sum_{m\ge0}\#\{i:\ell_i>m\}
       \ge\sum_{m\ge0}(n-d_m).
\]
A generating basis selecting \(d_m-d_{m-1}\) words at each level
(\(d_{-1}=0\)) will attain all three bounds. Call such a choice of
ranks a saturated basis.

For \(t=0\), breadth-first search, marking the sources zero and then
each unseen neighbour one level higher, gives distance sums
\[
\begin{array}{c|rrrrrr|r}
 &Z_L&Z_R&E&M_1&M_2&O&\text{sum}\\\hline
 C&907&319&556&3568&5766&426&11542\\
 J&233&907&948&5080&7278&524&14970
\end{array}
\]
From 44 and 45 in the right block the unique farthest of the 293
vertices of that block and its tail is 335 at distance 62. From \(C\)
every such distance is at most 62. Each block and join adds 14,
and the within-block sum from a port is 319. From \(C\) the \(t+1\)
blocks to the left contribute \(319+588i\), \(1\le i\le t+1\).
From \(J\) the \(t\) inserts use the same formula and the 293 old
vertices on the right each cost \(14t\) more. Hence
\[
\begin{aligned}
 \max_i d(J,i)&=14t+76,& \max_i d(C,i)&=\max(D,62),\\
 \sum_i d(C,i)&=294t^2+1201t+11542,&
 \sum_i d(J,i)&=294t^2+4715t+14970 .
\end{aligned}
\]
The last column \(e_{335}\) first occurs at \(D+1+14t+76=28t+104\).
Lemma~\ref{dim} charges one missing dimension at each early level,
so the lower bound for the sum is
\[
\begin{aligned}
 \sum_{m\ge0}(n-d_m)&=\sum_i(d(C,i)+d(J,i))+(D+1)k+D+8\\
 &=1176t^2+11796t+35927 .
\end{aligned}
\]
Summing the first times of isolation of the individual basis vectors
would count the same constraint repeatedly.

\section{Three prescribed directions}\label{transport}
We exhibit words \(w_s,w_v\) giving new columns at their respective levels
and, with \(s=uw_s\) and \(v=\pm uw_v\),
\begin{equation}\label{pair}
 (s,u)=\mu,\qquad (s,v)=-\mu^2,\qquad(u,v)=0.
\end{equation}
The minus sign is used only at \(t=0\), for computing in this frame.
The list uses the literal word since \(\tau_{-v}(\mu)=\tau_v(\mu)\).

\subsection*{No insertion}
Use the following words of lengths 55 and 56.
\begin{verbatim}
s yxyxYxyxyxYxyxYxyxYxyxyxYxyxYxyxYxyxyxYxyxYxyxYxYxyxYxy
v yxyxYxyxyxYxyxYxyxYxyxyxYxyxYxyxYxyxyxYxyxYxyxYxyxyxYxyx
\end{verbatim}
Applying \eqref{ex} gives
\[
\begin{aligned}
 s&=f_{116}+f_{14}-\mu e_{32}+\mu e_{56}+\mu f_2,\\
 v_{\rm raw}&=f_{196}+f_{44}+(2-\mu)e_2-f_{56}+\mu e_{110}+\mu f_{14}.
\end{aligned}
\]
Take \(v=-v_{\rm raw}\). Columns \(e_{56},e_{110}\) are new since
the distances from \(J\) are 27 and 28.

\subsection*{The shorter word with at least one insertion}
Use the strings \(p,h_1,k_1\)
\begin{verbatim}
p  yxyxYxyxyxYxyx
h1 YxyxYxYxyxYxy
k1 YxyxYxyxyxYxy
\end{verbatim}
and put \(q=h_1\word{x},\ P=pq^t\).
Change the last \word{y} of \(k_1\) to \word{Y} to give \(k'_1\).
Set \(w_v=Pk'_1\word{x}\). From 57 the prefix \(P\) leads to
the original left 32. The suffix reaches 15 and applies \word{x}.
The companion from 56 reaches 73 under \(p\) and returns there
after sixteen repetitions of \(q\). Applying the suffix at each
phase gives, starting with residue zero modulo 16,
{\small
\begin{verbatim}
195 128 107 104 125 175 192 135 180 220 158 197 181 178 112 56
\end{verbatim}
}
This table is obtained by starting at 73 and evaluating \(q\)
repeatedly, recording the image under \(k'_1\word{x}\) at each stage.
The companion remains a single \(f\)-row between 43 and 335 without
crossing a variable join. Denote its terminal position by \(j_t\). Then
\[
 v=f_{j_t}-f_{15}+\mu(e_3+f_{57}),\qquad |w_v|=D+1 .
\]
The column \(e_3\) is new. With one insertion use the separate word
\(w_s=(Ph_1)\word{x}(Pk_1)^{-1}\). Applying the letters gives
\[
 s=f_{50}-f_{15}+\mu e_{33}-\mu(f_{338}+e_{350}+e_{57}).
\]

\subsection*{The longer word with at least two insertions}
Set \(\lambda=-\mu\). Here \(k_1=h_1^{-1}\), and within one \(Z\)
the word \(h_1\) takes \(32\mapsto2,\ 2\mapsto14,\ 14\mapsto32\).
Write \(h_1[a,b]\) or \(k_1[a,b]\) for the string with its ends
adjusted. Use initial \word{Y} for even \(a\), \word{y} for odd \(a\),
and final \word{y} for even \(b\), \word{Y} for odd \(b\).
Either starting position of a port then gives the same position after
one letter, and the analogous assertion holds on reading backwards
from the destination.
\[
\begin{array}{cccc}
 t\bmod6&\text{bits}& b & c\\\hline
0&0&14&67\\
1&00010001&14&84\\
2&110&15&68\\
3&1100&14&57\\
4&00011&14&51\\
5&000000&15&78
\end{array}
\]
The first applicable values are \(6,7,2,3,4,5\), in that order.
Prepend groups of six zeros to make \(t+1\) bits. Starting at local 14
on the right, for the first bit \(d\) read \(k_1[14,2+d]\word{x}\).
For each further bit read \(h_1[a,2+d]\word{x}\) from the current
position \(a\). Each step ends at local \(32+d\) in the block to the
left. Finish with \(k_1[a,b]\) to the original left \(b\).
Call this outward word \(A\), and set
\[
 B=P h_1[32,b-12],\qquad w_s=A\word{x}B^{-1},\qquad |w_s|=2D+1 .
\]

We verify the finite rule. The positive term from 56 reaches \(b\).
The negative term from 57 reaches 72 or 62 on first bit 0 or 1.
A prepended group of six zeros gives the successive positions
\[
 72,\quad I_t.37,\quad I_t.31,\quad 59,\quad 50,\quad 66.
\]
From 66 the next segment again gives 72 or 62 according to its bit,
while the positive term has advanced six blocks. A further six-zero
group thus repeats the same calculation. The following table gives the
companion for the remaining bits. After the bar are the positions after
the last segment of \(A\), the central \word{x} and the first thirteen
letters \(h_1[32,b-12]^{-1}\) of the return, respectively.
Stars denote local positions in the last insert.
\begin{verbatim}
0          72                         | 84 80 67
00010001   72 *37 *31 69 57 51 78 55  | 68 72 84
110        62 61 48                   | 58 55 68
1100       62 61 48 82                | 51 66 57
00011      72 *37 *31 69 58           | 78 82 51
000000     72 *37 *31 59 50 66        | 55 58 78
\end{verbatim}
These are evaluations of the indicated segments with the transposition
table and \eqref{ex}. The negative term stays in the original right
block and the last insert.

For instance at \(t=2\) the bits are \(110\). The positive term
crosses to local 33 of \(I_2\), 33 of \(I_1\) and 32 of \(I_0\),
globally \(410,368,32\). The companion visits \(62,61,48\).
The entire row after \(A\) is \(f_{15}-f_{58}\). The central \word{x}
gives \(f_{15}+\lambda e_3+\lambda f_{57}-f_{55}\).
Only after \(h_1[32,3]^{-1}\) have the four terms moved to
\(2,32,44,68\), respectively. The unread part is \(N^2M\), where
\(N=q^{-1},\ M=p^{-1}\) denote words in this calculation.

In general call the point after these thirteen return letters the turn.
Put \(E_i=e_{i,32},\ G_i=f_{i,32}\) locally for this calculation.
At the turn the entire row is
\[
 z_0=f_2+\lambda E_0+\lambda f_{44}-f_c ,
\]
using \(f_bX=f_b+\lambda e_{b-12}+\lambda f_{42+b}\).
It remains to read \(N^tM\). For either half \(d=e,f\) the first row
of the table applies to \(i<t\) for \(N\) and \(i\le t\) for \(M\).
The second row includes the right end.
\[
\begin{array}{c|cc}
 &N&M\\\hline
 d_{i,32}&d_{i+1,32}&d_{i+1,15}\\
 f_{i,2}\ (i>0)&f_{i-1,14}&f_{i-1,3}\\
 f_{i,14}\ (1\le i\le t)&f_{i,2}&f_{i,33}\\
 f_2&-G_0-\lambda e_2&-f_{15}-\lambda e_{33}\\
 e_2&-E_0-2f_{44}&-e_{15}-2f_{75}
\end{array}
\]
The companion follows the \(N\)-cycle
\(67,78,51,57,68,84\). The specified \(c\) reaches 67 in \(t\)
steps and then 46 by \(M\). Put \(P_i=f_{44}N^i,\ Q_i=P_iM\).
The last two rows initialize the first two steps and the first three
rows give by induction, for \(2\le i\le t\),
\[
 z_0 N^i=\lambda E_i-G_{i-1}+\lambda E_{i-2}
                  +\lambda P_i+2\lambda P_{i-2}-f_c N^i .
\]
For \(0\le i\le t\), write \(j=t-\lfloor i/2\rfloor\).
The two rows for positions 2 and 14 give \(Q_i=f_{j,3}\) for
even \(i\) and \(Q_i=f_{j,33}\) for odd \(i\). In particular
\(Q_0=f_{t,3}\) and \(Q_1=f_{t,33}\), the values needed for
\(Q_{t-2}\) when \(t=2,3\). Applying \(M\) now gives
\[
 s=\lambda e_{57}-f_{t,15}+\lambda e_{t-1,15}
          +\lambda Q_t+2\lambda Q_{t-2}-f_{46}.
\]
For every \(t>0\) the column \(e_{57}\) is new at level \(2D+1\).
No \(j_t\) is 57, \(s\) has no original left \(f_3\), and the
displayed supports give \eqref{pair} directly. The separate treatment
of one insertion is needed because the recurrence uses two initial
expansions.

On each side of the turn split at the joins, retaining the central
three pieces of lengths \(13,1,13\). This gives \(2t+5\) segments of
length at most 14. In the return recurrence the three positions 32
use at most four adjacent blocks during one step, the two \(P\)-terms
at most three, and the companion the right block. The initial steps
and outward journey satisfy the same bound by the tables. Thus at most
eight possibly separated \(Z\)'s are read in a segment. This says
nothing about the memory for basis selection.

\section{From three conjugates to a connected saturated basis}\label{basis}
Put \(U=W,\ S=\tau_s(\mu),\ V=\tau_v(\mu)\) and form
\(g=SVSU^{-1}V^{-1}SV^{-1}S^{-1}\).
On a row \(au+bs+cv\) the maps \(U,S,V\) increment just their own
coordinate by \(\mu^2 b,-\mu^2 a+\mu^3 c,-\mu^3 b\), respectively.
Inversion reverses the increment. With \(i=\mu-1\), the eight successive
triples from \(u\) are
\[
\begin{aligned}
(1,i,0)&\to(1,i,-\mu)\to(1,1-i,-\mu)\to(1+\mu,1-i,-\mu)\\
 &\to(1+\mu,1-i,-1)\to(1+\mu,-\mu,-1)\\
 &\to(1+\mu,-\mu,0)\to(1+\mu,0,0).
\end{aligned}
\]
Consequently \(U^g=\tau_u(\mu(1+\mu)^2)=\tau_u(1+\mu)\).
Parameters on one direction add. Since \(\mu,1+\mu\) are independent
over the prime field, we have the whole group
\(U_u=\{\tau_u(c):c\in K\}\). These eight operations are products of
list entries and their inverses.

Build a saturated basis, starting with the empty word. At \(t=0\)
give priority to \(u,s,v_{\rm raw}\) at levels \(0,55,56\).
For \(t>0\) give priority to \(u,v,s\) at \(0,D+1,2D+1\).
The new columns proved in Section~\ref{transport} allow this.
Precisely, if \(\Bcal_{m-1}\) consists of the words newly selected at
level \(m-1\), then
\[
 U_m=U_{m-1}+\Span_K\{uwg:w\in\Bcal_{m-1},\ g\in\alp\}.
\]
Extending rows of \(U_{m-2}\) by one letter gives rows of \(U_{m-1}\).
At a prescribed level first evaluate the required word in full. Its
class modulo \(U_{m-1}\) is nonzero. Complete a quotient basis using
the actual extensions on the right. No proper prefix of the prescribed
word has to be among the selected words.

Join basis rows having nonzero pairing. If disconnected, let \(A\)
be the span of the component containing \(u\). This includes all three
reserved rows by \eqref{pair}. The component spaces form an orthogonal
direct sum of the whole space and are nondegenerate. Choose a shortest
basis word outside \(A\), with row \(b=uaw\) where \(a\) is its first
letter. By saturation \(c=uw\in A\) and \(c\ne0\). Since \(uX=u\),
the first letter is not \word{x}. Interchanging \word{y} and \word{Y}
in that position alone gives the row \(-b-c\), by the three-term
relation for \(u\). Modulo the preceding level this is \(-b\), so the
basis and all its filtered spans are preserved. For any row \(d\)
of the old component of \(b\), we have \((c,d)=0\), since \(c\in A\).
Thus \((-b-c,d)=-(b,d)\), preserving all former edges. On \(A\)
the new row induces the functional of \(-c\), nonzero by
nondegeneracy. This gives an edge to \(A\).
The number of components strictly decreases,
with none of the prescribed words changed. Iteration gives the required
connected basis.

\section{Propagation of parameters and generation}\label{full}
Suppose \(U_x\) is available, \(\tau_y(\mu)\) is an entry and
\(d=(x,y)\ne0\). Then
\[
 x\tau_y(\mu)\tau_x((\mu d^2)^{-1})=\mu d\,y .
\]
Conjugating \(U_x\) yields \(U_y\). Thus all directions of our
connected basis have full parameter groups.

Let \(T\) consist of the nonzero vectors whose full groups occur in
the generated subgroup. It is closed under nonzero scaling and contains
\(x+\alpha y\) whenever \(x,y\in T,\ (x,y)\ne0,\ \alpha\in K\).
The pairing graph on \(T\) is connected since each nonzero vector
pairs nontrivially with some basis row.
For any at most three nonzero linear functionals there is a member
of \(T\) avoiding all their kernels. Impose the conditions one at a
time. Among points satisfying the old ones choose \(x_0\) closest to
the set where the new functional is nonzero. If the distance is
positive, take a shortest path \(x_0,x_1,\ldots\). Replace \(x_0\) by
\(x_0+\alpha x_1\) with \(\alpha\ne0\). Each of at most two old
conditions forbids at most one value. At distance one the new condition
now holds. At distance at least two, \((x_0,x_2)=0\) by minimality,
so the new point is adjacent to \(x_2\). Both outcomes contradict
minimality.

For independent orthogonal \(x,y\in T\), find \(z\in T\) pairing
nontrivially with \(x,y,x+y\). Then \(x+z,y-z\) belong to \(T\)
and pair to \(-(x+y,z)\ne0\). Their sum lies in \(T\), so
\(T\cup\{0\}\) is the entire space.
For completeness, if \((a,b)\ne0\), the transvection along \(b-a\)
with parameter \((a,b)^{-1}\) takes \(a\) to \(b\). For orthogonal
nonzero vectors use an intermediate vector pairing with both. After
matching the first vector \(e\) in a hyperbolic pair, match its
partners \(a,b\), where \((e,a)=(e,b)=1\), via \(a+\gamma e\)
with \(\gamma\ne0,-(a,b)\). Both moves fix \(e\).
Induction on the perpendicular complement proves full generation.
The basis realizes the three bounds of Section~\ref{cost}, and its
image realizes the same bounds in the quotient. This proves
Theorem~\ref{main}.

\section{A word for the seed in the triangle pair}\label{seed}
We have used \(W\) as an initial transvection. We now verify the
triangle relations and membership \(W\in\langle X,Y\rangle\).

On one \(Z\) and on the original right \(Z\) with its tail, respectively,
the permutation \(d=\xi y_0\) before the chain joins has cycle shapes
\(7^6\) and \(1^6 7^{41}\), by following each unused position in the
table. If two pairs of involution-fixed positions \((a,b),(a',b')\)
satisfy \(ad=b,\ a'd=b'\), then joining them replaces \(d\) by
\((a\,a')(b\,b')d=(b\,b')d(b\,b')\).
The three ports of one \(Z\) start in different seven-cycles.
Writing \(Z_0=h(\xi)Y\), we have \(P_0^{Z_0}=P_1\), so
\(XY=P_1 Z_0 P_1\). This gives \(X^2=Y^3=(XY)^7=I\).
The images of \(e_1\) under the three maps are \(e_4,e_2,e_5\),
respectively, giving exact orders even modulo the centre.

Use the following compressed word. Letters \word{a}, \word{b},
\word{c} stand for the indicated group elements and upper-case
\word{A}, \word{B}, \word{C} for their inverses.
\[
 a=[X,Y]^{13},\quad b=a^Y,\quad c=a^{Y^{-1}},\quad
 J_0=(a^2b^{-1})^{245},\qquad K_0=[J_0,J_0^{ac}].
\]
\begin{verbatim}
p0 Yx
q0 yx
g0 YxyxYxyxyxYxy
l0 BacbAbCCAC
r0 BabAbCbbbcb
h0 CbACAA
\end{verbatim}
Reading the six strings as \(p_0,q_0,g_0,l_0,r_0,h_0\), put
\begin{equation}\label{seedword}
\begin{aligned}
 S_0&=K_0^{l_0p_0^{-1}},\qquad D_0=K_0^{r_0q_0^{-1}},\qquad G=g_0h_0,\\
 R_0&=(XS_0)^2((XS_0^{-1})^2)^{-1},\\
 W&=[R_0,R_0^G]^{S_0^{-1}D_0^{-1}} .
\end{aligned}
\end{equation}

\subsection*{The thirteenth power}
To prove the last equality, consider the permutation commutator
\(c_0=[\xi,y_0]\). At an unused port of a \(Z\) write its two
positions temporarily as \(a_*,b_*\). The first lies in a cycle of
length 13 and reaches \(b_*y_0\) in seven steps. The second is fixed.
Write \(j=(a_*\,a_*')(b_*\,b_*')\) for the join. As \(j\)
commutes with the old involution, the new commutator is
\(j c_{\rm old} j^{y_0}\). Since \(a_*y_0=b_*\) and
\(c_{\rm old}\) fixes both \(b_*,b_*'\), the two copies of
\((b_*\,b_*')\) cancel. This leaves
\[
 (a_*\,a_*')c_{\rm old}(b_*y_0\,b_*'y_0).
\]
Thus the two cycles exchange the six positions after their starting
points and return to their own seventh positions, retaining length 13.
There are no other nontrivial cycles in a single \(Z\). In the original
right \(Z\) with the fixed tail attached but no left join, the cycles
from 44 and 56 are
\[
\begin{aligned}
 &(44\,47\,64\,82\,80\,71\,46\,43\,53\,84\,78\,81\,49),\\
 &(56\,59\,66\,52\,50\,72\,58\,55\,68\,54\,48\,51\,61).
\end{aligned}
\]
Positions 45 and 57 are fixed. Joining from right to left, each new
block has its other two port cycles unchanged. Consequently \(c_0^{13}\)
acts trivially on the left and all inserts and has its old thirteenth
power on the right and tail.

Write \(B_0=h(c_0)\) in this section and \(T_i=P_0^{B_0^i}\).
The three marked cycles were never joined. We have \(P_1=P_0^Y\)
and \(P_1^Y=T_7\). Also \(h(\xi)^Y\) fixes positions 1, 13, 55,
so commutes with \(T_7\). In \(XX^Y\) the two copies of \(P_1\)
cancel, giving
\[
 [X,Y]=T_0 B_0 T_7=(T_1\cdots T_6)^{-1} B_0 (T_1\cdots T_6).
\]
Indeed the planes have disjoint supports at distinct phases modulo 13,
return after one period, and \(T_iB_0=B_0T_{i+1}\).
In particular \(B_0^{13}\) fixes the support of each \(T_i\)
pointwise and commutes with \(T_1\cdots T_6\). Hence
\([X,Y]^{13}=(T_1\cdots T_6)^{-1}B_0^{13}(T_1\cdots T_6)=B_0^{13}\).
Thus \(a\) acts
as the simultaneous lift of a permutation supported in the fixed right
part.

\subsection*{Moving the support}
The remaining permutation checks use just the original six blocks.
Form \(a,b,c\) as above and follow each unused point in turn. The
nontrivial cycle lengths of \(a^2b^{-1}\) are \(245,2,2\), and
\[
 J_0=(63\,107)(74\,104),\quad J_0^{ac}=(74\,108)(77\,273),
 \quad K_0=(74\,108\,104)
\]
on both halves. For the ordered triple \(\kappa=(74,108,104)\)
the strings give
\[
\begin{aligned}
 \kappa l_0&=(58,226,251)=(56,228,230)p_0,\\
 \kappa r_0&=(58,235,244)=(57,228,230)q_0,\\
 (2,14,228,230)G&=(32,2,228,230).
\end{aligned}
\]
Every bare \word{x} in these evaluations avoids the exceptional inputs
and the variable joins. Hence \(S_0,D_0\) lift respectively
\((56\,228\,230),(57\,228\,230)\) and fix all other basis rows.
In detail, the original three-cycle fixes the orthogonal complement of
its three hyperbolic planes pointwise. Its conjugate does the same for
their images, which are known on \emph{both} halves by the preceding
calculation. Mere preservation of the form would not establish this
pointwise assertion. Only the displayed images are needed for \(G\).

\subsection*{The final commutator}
Set \(v_0=f_2+\mu e_{14},\ w=f_{228}-f_{230}\).
The permutation \(\xi\) interchanges 228 and 230 and inverts \(S_0\).
Substituting the plane negations gives
\[
 R_0=I+2N_{v_0},\qquad zN_r=(z,r)w+(z,w)r.
\]
Indeed replacing the first plane vector \(A\) by \(A+d\) with
\(d\perp A,B\), the product of the old and new negations adds
\(2((z,B)d+(z,d)B)\) to \(z\). For the two squares take respectively
\(d=f_{228}-f_{56}\) and \(d=f_{230}-f_{56}\).
The cross products of these increments vanish. Now \(wG=w\),
\(v_0G=f_{32}+\mu e_2=v_1\) and \((v_0,v_1)=-\mu\).
The two orders of multiplication of \(N_{v_0},N_{v_1}\) give
\(-\mu(z,w)w\) and \(\mu(z,w)w\), and all triple products vanish.
The commutator is therefore \(\tau_w(-8\mu)\).
The last conjugator sends \(w\) to \(u\), and \(-8\mu=\mu\).
This proves \eqref{seedword} without using a full alternating group
on the graph.

\begin{corollary}
The pair \(X,Y\) generates \(\Sp_n(9)\) and projects to a generating
pair of \(\PSp_n(9)\), in both cases with orders \(2,3,7\) for the
two generators and their product.
\end{corollary}
Indeed every entry of the successful list now belongs to the original
group, so the assertion follows from Theorem~\ref{main} and the order
calculation above.

\appendix
\section{Reproducing the finite parts}
\subsection*{Distance and row checks}
Use the three neighbour functions of Section~\ref{model} first on a
single block from each port and then with no inserts from \(C,J\).
The sums for the latter two sources in the first three cases are
\((11542,14970),(13037,19979),(15120,25576)\).
For comparison the rank costs are
\[
\begin{array}{r|rrr}
 t&N&R&L\\\hline
0&670&104&35927\\
1&754&132&48899\\
2&838&160&64223\\
3&922&188&81899\\
7&1258&300&176123
\end{array}
\]
At \(t=3\), the first instance where \(D>62\), the two sums
are \(17791,31761\) and the two maxima are \(69,118\).
Thus \(R_{\min}=69+1+118=188\) and the lower bound for \(L\) is
\(17791+31761+70\cdot461+69+8=81899\).
At \(t=0\), \(U_0\) has dimension one and \(U_1\) has basis
\(u,uY\). These rows are independent by their supports, while
\(uX=u\) and \(uY^{-1}=-u-uY\). There is one constraint through level 34, so the sum is
\(11542+14970+28\cdot335+35=35927\).

Encode \(a+b\mu\) by \(a+3b\), \(0\le a,b<3\). Multiplying by
\(c+d\mu\) gives the two coordinates \(ac+bd,ad+bc-bd\) modulo three.
For every nonzero entry apply the permutation or \eqref{ex}, combine
coincident positions and remove zeros. To verify the short-word cycle,
start at 73 and record the terminal images until the first return.
For the long word, check the six bit strings and the six-zero reset
one segment at a time, then apply the two inverse strings to each row
of the return table. The outward reset allows translation of the block
index. The return uses a recurrence, so the two phase periods need
not agree. Check zero and one insertion separately.

\subsection*{Expansion cost}
Let \(\ell\) denote unreduced length. Inversion preserves length,
products add lengths, and conjugation adds twice the conjugator length.
Equation~\eqref{seedword} gives
\[
\begin{aligned}
\ell(a)&=52,\qquad \ell(b)=\ell(c)=54,\\
\ell(J_0)&=245(2\cdot52+54),\qquad
\ell(K_0)=4\ell(J_0)+4(52+54),\\
\ell(S_0)&=\ell(K_0)+2(\ell(l_0)+\ell(p_0)),\\
\ell(D_0)&=\ell(K_0)+2(\ell(r_0)+\ell(q_0)),\\
\ell(W)&=16(1+\ell(S_0))+4(\ell(g_0)+\ell(h_0))+2(\ell(S_0)+\ell(D_0)).
\end{aligned}
\]
The intermediate lengths are
\[
\begin{aligned}
(\ell(l_0),\ell(r_0),\ell(g_0),\ell(h_0))&=(534,590,13,318),\\
(\ell(J_0),\ell(K_0))&=(38710,155264),\\
(\ell(S_0),\ell(D_0),\ell(G),\ell(R_0))&=(156336,156448,331,625348).
\end{aligned}
\]
Thus \(\ell(W)=3\,128\,284\). With this expansion fixed and entries
concatenated independently, charging both directions gives a minimum
\(3\,128\,284n+2L_{\min}\). Changing the seed, allowing free
permutations or sharing subwords changes the problem. The local bound
in Section~\ref{transport} allows distant reads and does not establish
an adjacent-block bound.

\section*{Computations and data}
All input permutations, exceptional rows, words and finite checks are
specified above. The accompanying Python program reads the data from
the source and checks finite instances, including the full seed action
for \(t=0,1,2\) using the compressed word. The proof for arbitrary
\(t\) uses the join and phase recurrences, independently of how many
instances are run.

\section*{AI assistance}
OpenAI Codex assisted with mathematical exploration, proof development,
code, checks and preparation of the English text.

\end{document}